\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,etoolbox}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{tikz,needspace,booktabs,xcolor}
\usetikzlibrary{arrows.meta,positioning}
\definecolor{inkblue}{HTML}{234E62}
\definecolor{paleblue}{HTML}{EEF5F7}
\definecolor{palewarm}{HTML}{F8F3EA}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Id}{\operatorname{Id}}

\newcommand{\TV}{\operatorname{TV}}

\newcommand{\disc}{\operatorname{disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\vecop}{\operatorname{vec}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\e}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\Nphys}{D_{\mathrm{phys}}}
\newcommand{\Alg}{\mathcal A}
\newcommand{\Gen}{\mathcal L}
\newcommand{\Poly}{\operatorname{poly}}
\hypersetup{pdftitle={Fast Propagation of Normal Dissipative Dynamics},
  pdfauthor={Harjas Sandhu},
  pdfsubject={Certified matrix propagation and joint sampling for collective open quantum systems},
  pdfkeywords={dissipative dynamics, normal matrices, superadiabatic transport, quantum sampling, bit complexity}}
\title[Fast propagation with strong damping]{Fast Propagation of Normal Dissipative Dynamics}
\author{Harjas Sandhu}
\address{The University of Queensland}
\email{harjas.sandhu@student.uq.edu.au}
\date{19 November 2026}
\subjclass[2020]{Primary 65L05; Secondary 81P68, 81Q20, 68Q17}
\keywords{normal dissipative generators, fast propagation, spectral crossings, collective quantum dynamics, total variation sampling}
\patchcmd{\abstract}
  {\item[\hskip\labelsep\scshape\abstractname.]}
  {\item[]\begingroup\centering\scshape\abstractname\par\endgroup
   \smallskip\noindent\ignorespaces}
  {}{\PackageError{abstract-layout}{Could not format the AMS abstract heading}{Check the abstract environment in amsart.cls.}}
\begin{document}
\raggedbottom
\begin{abstract}
We give a deterministic bit algorithm for the full endpoint of a linear evolution whose leading matrix path is pointwise normal and dissipative. For explicit rational input, arbitrarily large oscillation and damping enter the cost through their encoding lengths. The algorithm allows exact spectral crossings and charges an additional polynomial perturbation by its numerical norm bound. It groups eigenvalues locally and separates forward scalar evolution from bounded residual block evolution. An exact rational reduction then gives a classical sampler for the joint readout of permutation-equivariant Lindblad dynamics, with site-dependent product preparations and measurements and a binary-encoded number of drive periods. At this time scale, constant-error prediction of one output probability is PSPACE-hard for a fixed-dimensional nearest-neighbor chain with a self-adjoint, unital, purely dissipative generator.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\clearpage
\section{Introduction}\label{sec:intro}

A narrow avoided crossing can affect the final state even when modes rotate
and decay extremely quickly. Time stepping may spend most of its work on the
rapid motion outside the crossing. A scalar exponential can be evaluated to
absolute accuracy from a binary description of its exponent. Can a matrix
evolution be evaluated at a comparable cost when its eigenspaces move and its
spectral gaps are unknown?

We prove such a result for a pointwise normal dissipative matrix path with rational coefficients. The principal rate, the coefficient magnitudes, and the inverse size of a resolvable spectral gap enter through bit lengths. A bounded, possibly nonnormal perturbation is also allowed, with a cost polynomial in its numerical norm bound. The construction makes spectral partitions locally. It computes a basis-free evolution in each resulting block and integrates the scalar parts in the forward direction. Exact crossings and permanent multiplicities are both covered.

For permutation-equivariant open dynamics, the endpoint has a representation
in a polynomial-dimensional algebra. An exact rational reduction lets us
compile the channel and sample the entire labelled measurement string.
The input and measurement may differ at each site, and the same description
permits binary powering of a repeated drive.

A local description can encode an exponentially large matrix. We prove a
boundary in a purely dissipative setting. An autonomous nearest-neighbor
chain with rational, reversible jumps encodes a space-bounded computation
in a single terminal bit. A time sufficient for the readout is supplied in
binary.

\subsection*{Relation to earlier work}

Hu and Bremer compute frequency-independent representations of fundamental matrices using scalarization and slowly varying phase functions \cite[Sections 2 and 4--5]{hub}. Their main formulation uses distinct interior eigenvalues, and discusses subdivision at turning points. The guarantee here is uniform bit complexity for the exact rational input, including coalescing scales and a specified absolute operator accuracy. A preceding rational-Hermitian construction develops the discriminant-based acquisition used here \cite{hermnative}. Spectral transport by corrected projectors belongs to superadiabatic theory \cite[Theorem 2.1]{joye}. We use a local version with an acquired spectral split, and prove its finite evaluation cost. Certified holonomic evaluation also gives fast evaluation uniform in the argument for a fixed equation under the hypotheses of \cite[Theorem 1]{vdh}.

For contracting evolutions, Avron, Fraas, Graf and Grech
give a slow-manifold expansion when the zero eigenspace is uniformly
isolated and the range complements the kernel
\cite[Theorem 6]{afggcontracting}. The endpoint problem here asks for
every initial vector and also follows groups of moving eigenvalues
outside the instantaneous stationary subspace.

Linear combinations of Hamiltonian propagators give operator identities
for nonunitary evolution \cite[Theorem 1]{all}. The standard uniform
quadrature bounds for their rapidly decaying kernels
\cite[Theorem 6 and Lemmas 10--12]{acl} charge the numerical integrated
norm of the dissipative part. The strong normal dissipative part
considered here can have exponentially large action. Its scalar decay
is handled within the spectral construction.

Efficient representations of permutation-invariant operators and their contractions are established \cite[Appendices D, F and G]{abkl}. Permutation-invariant density-matrix reductions for open systems also have mature implementations \cite[Section 2.2]{psiquasp}. Our use of the full equivariant algebra retains labelled readouts and requires a reduction preserving normality exactly over the rationals. For the obstruction, reversible clock encodings already give hardness of time-average observables of local Hamiltonians \cite[Theorems 1--2]{wocjan} and of convergence tests for succinct reversible Markov chains \cite[Section 5]{bbm}. The reduction below gives a fixed-alphabet geometric chain, an explicit finite observation time, and one-site readout with equal-rate dissipative jumps.
\Needspace{17\baselineskip}
\section{Overview of the construction}\label{sec:overview}

For a normal matrix, the instantaneous spectral projections are orthogonal. Along a rational path, the singularities of their analytic continuations are controlled by the roots of a polynomial. A root close to the real axis calls for smaller panels nearby. Geometric refinement makes the number of panels depend on the logarithm of the inverse distance, even at a very narrow crossing.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  box/.style={draw=inkblue,fill=paleblue,rounded corners=3pt,
              minimum height=11mm,text width=37mm,font=\small,align=center},
  endbox/.style={box,fill=palewarm},
  arr/.style={-{Stealth[length=2.3mm]},thick,draw=inkblue},
  node distance=6mm and 6mm]
  \node[box] (mesh) {Find local\\spectral disks};
  \node[box,right=of mesh] (cluster) {Group nearby\\eigenvalues};
  \node[box,right=of cluster] (advance) {Separate scalar and\\block evolution};
  \draw[arr] (mesh) -- (cluster);
  \draw[arr] (cluster) -- (advance);
  \node[endbox,below=of advance] (full) {Compute the full\\matrix endpoint};
  \node[endbox,left=of full] (channel) {Recover the\\collective channel};
  \node[endbox,left=of channel] (sample) {Sample the labelled\\joint readout};
  \draw[arr] (advance) -- (full);
  \draw[arr] (full) -- (channel);
  \draw[arr] (channel) -- (sample);
\end{tikzpicture}
\caption{The spectral construction computes an explicit matrix propagator. For collective dynamics it runs in a compact rational representation, from which the physical channel and the joint readout are evaluated.}
\label{fig:overview}
\end{figure}

On each panel, eigenvalues whose separation would give expensive or inaccurate decoupling are kept in the same block. Across blocks, the gap is large in units of the panel length and the rate. Iterated projector corrections then make the error of block transport exponentially small in the number of iterations. Within a block, subtract an original eigenvalue from the generator. The remaining matrix has bounded action in panel coordinates. Its evolution and inverse can be computed by Taylor series.

Forward evolution matters even for the simplest damped example. Consider \(A=\operatorname{diag}(-a,0)\), \(B=0\), with \(a>0\) and unit elapsed time, and suppose both entries are treated as one block. Using \(-a\) as the reference gives
\[
 \e^{-\Omega a}\operatorname{diag}(1,\e^{\Omega a})
       =\operatorname{diag}(\e^{-\Omega a},1).
\]
The scalar may be much smaller than the requested absolute endpoint error, but its product with the second residual entry is exactly one. The algorithm bounds the residual amplification before deciding how accurately to evaluate a scalar. It never inverts a fully damped transition.

For collective dynamics the principal generator and the additional perturbation belong to an algebra of invariant operators on Liouville space. A rational realization preserves their adjoints and products, so the same matrix solver applies. The resulting channel coefficients can be contracted against a heterogeneous preparation and any prefix of a product measurement. Small prefixes are handled through their probability mass in the total-variation analysis.

The size that matters to the matrix solver is the dimension of the
representation it is given. The collective algebra reduces that size
without discarding labelled outputs. A nearest-neighbor description can
remain compact even when the dynamics explore an exponentially long
configuration path. The hardness construction puts a computation on
such a path and reads its final answer from one site.
\Needspace{18\baselineskip}
\section{Main results}\label{sec:results}

Write \(\Q(\ii)\) for the complex rationals. All rational numbers are given in
binary. For matrices, \(\norm{\cdot}\) denotes the Euclidean operator norm.
For linear maps on matrices, \(\norm{\cdot}_{2\to2}\) denotes the
Hilbert--Schmidt induced norm. An operator is dissipative if its Hermitian
part is negative semidefinite. A path is pointwise normal if each of its
matrices commutes with its own adjoint.

\begin{theorem}[Explicit normal dissipative propagation]\label{thm:matrix}
Let \(A(t)\) and \(B(t)\) be explicitly supplied \(m\times m\) matrix
paths on \([0,1]\). The entries of \(A\) are rational functions over
\(\Q(\ii)\) with no poles on the interval, and \(B\) is polynomial over
\(\Q(\ii)\). Coefficient lists are dense. Assume, for every real \(t\) in
the interval, that
\[
 A(t)A(t)^*=A(t)^*A(t),\qquad A(t)+A(t)^*\preceq0,\qquad
 \norm{B(t)}\le M.
\]
Let \(\Omega>0\) and \(M\ge0\) be supplied rationals. For every integer
\(s\ge1\), a deterministic bit algorithm returns a dyadic matrix
\(\widehat U\) satisfying
\[
 \norm{\widehat U-U(1,0)}\le 2^{-s},\qquad
 \partial_t U(t,u)=(\Omega A(t)+B(t))U(t,u),\qquad U(u,u)=I.
\]
Work and storage are polynomial in \(m\), the degrees, the total input
bit length, \(1+M\), and \(s\). The hypotheses allow exact crossings,
permanent degeneracies and noncommutation at distinct times. A gap,
eigenbasis or spectral partition need not be supplied.
\end{theorem}

For the next statement, a collective description is a coefficient list
in the occupation basis of the algebra commuting with site permutations
on Liouville space. We define that basis in \cref{sec:collective}. The
list describes the generator as an operator on all matrices, including
matrices that break the symmetry.

\begin{theorem}[Reusable collective channel and joint readout]\label{thm:collective}
Fix the local Hilbert dimension \(d\). On \(n\ge1\) sites, let
\(\Gen(t)=\Omega A(t)+B(t)\) have polynomial paths supplied in the
collective description with coefficients in \(\Q(\ii)\).
Assume that \(A(t)\) is pointwise normal and dissipative in the
Hilbert--Schmidt inner product, that \(\norm{B(t)}_{2\to2}\le M\), and
that the physical propagators are completely positive and trace
preserving (CPTP). The last hypothesis holds, for example, for
time-dependent Lindblad generators. For a binary integer \(r\ge0\),
write \(\Phi^{\,r}\) for \(r\) copies of the unit-period channel.
The following operations use bit work and storage polynomial in \(n\),
the input lengths, \(1+M\), \(s\), and \(\log_2(r+1)\).
\begin{enumerate}
\item Deterministically compile a rational linear map
      \(\widehat\Phi_r\) in the same algebra with
      \(\norm{\widehat\Phi_r-\Phi^{\,r}}_\diamond\le 2^{-s}\).
\item Given a rational product input and product effect, evaluate the
      event probability to additive error \(2^{-s}\). Given a rational
      product input and explicitly listed local POVMs, sample the
      entire labelled outcome string within total variation
      \(2^{-s}\) of its exact law. The query lengths are also charged.
      The preparations and measurement settings may be chosen
      independently at each site.
\end{enumerate}
A single map compiled to the requested precision, with
\(\lceil\log_2(2n)\rceil\) extra accuracy bits for sampling, serves all
queries of these forms. A supplied finite sequence of rational-duration
segments can define the period. In this case the same assumptions apply
to each segment in unit-interval coordinates, and the bound also
charges the number of segments and their numerical bounds on the
rescaled \(B\).
\end{theorem}

For a linear map \(T\), its diamond norm is the supremum of
\(\norm{(T\otimes\Id)(Z)}_1\) over finite reference dimensions and
\(\norm{Z}_1\le1\). For finite probability distributions, total
variation is half the \(\ell^1\) distance. The approximating linear map
in the theorem can be used without ensuring that it is itself a
channel.

\Needspace{11\baselineskip}
\begin{theorem}[Nearest-neighbor hardness at binary time]\label{thm:hard}
There is a fixed local Hilbert dimension for which the following task
is PSPACE-hard under polynomial-time reductions. Given a one-dimensional
nearest-neighbor Lindbladian, a product basis state, a single-site
basis projector or a sum of such projectors, and a binary terminal
time, estimate the observed probability to absolute error \(1/4\).
Hardness holds for time-independent, unital, Hilbert--Schmidt
self-adjoint generators built exclusively from one- and two-site
matrix-unit jumps in forward and adjoint pairs, with unit rates and a
constant number of terms per bond. The diagonal dynamics from the
specified input are a symmetric continuous-time walk on a path.
The reduction has probability at most \(1/32\) on no-instances and at
least \(31/32\) on yes-instances.
\end{theorem}

In particular, an algorithm with bounded polynomial running time that
sampled the full product readout of all such compact local inputs
within total variation \(1/4\) would imply
\(\mathsf{BPP}=\mathsf{PSPACE}\). The comparison uses the same
binary convention for time. The local reduction uses exponentially
large numerical time and can have other invariant components.
\section{Propagation with a moving normal generator}\label{sec:propagation}

\subsection{A mesh determined by the input}

Write \(G=\Omega A+B\), \(m_0=\lceil M\rceil\), and set
\(\theta=2^{-s-4m_0-12}\). The energy inequality gives
\(\norm{U(t,u)}\le \exp(M(t-u))\) for \(t\ge u\).
In particular, changing the generator by an integrable \(\mathcal E\)
of integrated norm \(\eta_1\) changes the endpoint by at most
\(\eta_1\exp(M+\eta_1)\). Indeed, the changed evolution has norm at
most \(\exp(M(t-u)+\int_u^t\norm{\mathcal E(v)}\,dv)\), and Duhamel's
formula bounds the difference of the two endpoints.

Let \(\Delta\) be the discriminant of the monic squarefree characteristic
polynomial of a polynomial numerator of \(A\). We also record the
roots of its pole denominator. By \cref{lem:mesh}, we can compute a
rational bound \(L_A\ge \max_{[0,1]}\norm{A}\) and cover the real
discriminant roots on the interval by short dyadic intervals, of total
length at most \(\theta/(1+\Omega L_A+M)\). We put \(G=0\) on these
intervals in the comparison evolution. The integrated error is at
most \(\theta\).

The complementary set is partitioned into \(Q\) panels
\([c-\ell,c+\ell]\). Here and below a zero-length panel is omitted.
The mesh certification gives a disk \(D(c,R)\), \(R=1024m\ell\),
on each panel. On it, the original distinct eigenvalues
\(\lambda_a\) are holomorphic, the projector onto any union of their
branches has norm at most 2, and all pairwise gap moduli are within a
factor 2 of their values at \(c\). The same disk has
\(\sup_{D(c,R)}\norm{B}\le2M\). The disk and panel data have polynomial
bit lengths, and there are polynomially many panels even when the
distance of a discriminant root from the interval is exponentially
small. \Cref{app:disks} proves these statements.

\subsection{Grouping the eigenvalues on each disk}

Set
\[
 N=\left\lceil\log_2\!\frac{Q+1}{\theta}\right\rceil+5,\qquad
 T_*=2^{22}m^4(N+m_0+1),\qquad
 b=\frac{T_*}{\Omega R},\qquad g=b/2.
\]
Approximate the distinct original eigenvalues at \(c\) to error \(b/100\).
Join two approximations at distance at most \(3b/2\), and take
connected components. Each component has true center diameter at most
\(2mb\). Between components the distance is at least \(b\).
Thus throughout the disk each cluster has diameter at most \(4mb\),
and any two clusters are separated by at least \(g\). All tests can
use squared rational distances. The computation and identification of
distinct center roots are described in \cref{app:arithmetic}.

For a cluster at a given \(z\in D(c,R)\), take the positively oriented
boundary of the union of complex disks of radius \(g/4\) about its
eigenvalues. Include any inner boundary with the opposite orientation.
Its length is at most \(2\pi m g/4\). The distance from the contour to
every eigenvalue of \(A(z)\) is at least \(g/4\). By spectral
decomposition, the original resolvent has norm at most \(8m/g\).
If \(\norm{E}\le \eta=g/(128m^3)\), the resolvent of \(A(z)+E\) on
that contour has norm at most \(16m/g\) by the Neumann series. Let
\(P_a(E)\) be its Riesz projector for this cluster. The integral and
the resolvent identity imply
\begin{equation}\label{eq:riesz}
 \norm{P_a(E)}\le 2+\frac{32m^3}{g}\norm{E}<3,\qquad
 \norm{P_a(E)-P_a(F)}\le\frac{64m^3}{g}\norm{E-F}
\end{equation}
for \(\norm{F}\le\eta\) as well.
Locally in \(z\), a contour can be held fixed. For a holomorphic
perturbation \(E(z)\), continuation of the contours and the homotopy
from zero to \(E(z)\) give holomorphic projectors with constant ranks.
The cluster contours are disjoint, and the ranks sum to \(m\).
Consequently the projectors are complete and pairwise annihilating,
and commute with \(A+E\). The same reasoning permits contours enclosing
all eigenvalues if there is only one cluster.

\subsection{Correcting the transport}

A moving projector gives an instantaneous decomposition. Even if a
generator commutes with it at each time, the actual evolution may carry
a vector outside its instantaneous range. We correct the generator by
a small amount so that an adjusted decomposition is transported
exactly.

Set \(J_{-1}=0\), and recursively define
\[
 A_j=A+\frac{B-J_{j-1}}{\Omega},\qquad
 P_{j,a}=P_a\bigl((B-J_{j-1})/\Omega\bigr),\qquad
 J_j=\sum_a P_{j,a}'P_{j,a}.
\]
All the derivatives in this subsection are with respect to \(t\).
The initial perturbation lies in the ball of \eqref{eq:riesz}.
Cauchy's estimate on shrinking the radius by \(R/4\) gives
\(\norm{J_0}\le36m/R\) on \(D(c,3R/4)\).
For \(j=1,\ldots,N\), shrink the radius by \(h_s=R/(4N)\).
On the larger disk for a step, suppose that the earlier connection
sums are bounded by \(72m/R\). The inequality
\((2M+72m/R)/\Omega\le\eta\) follows from the choice of \(T_*\).
Thus \eqref{eq:riesz} applies to both sets of projectors.
On the smaller disk, Cauchy's estimate and the difference-of-products
identity yield
\begin{equation}\label{eq:contraction}
 \norm{J_j-J_{j-1}}_{\rm smaller}
 \le\frac{384m^4}{\Omega g h_s}
      \norm{J_{j-1}-J_{j-2}}_{\rm larger}.
\end{equation}
In fact, in a product \(P_{j,a}'P_{j,a}\), the derivative of the
projector difference costs \(1/h_s\) times its outer bound, and a
projector or its derivative costs \(3\) or \(3/h_s\), respectively.
The multiplier in \eqref{eq:contraction} is
\(3072m^4N/T_*<1/2\). Induction, with \(\norm{J_0}\) as its base,
gives \(\norm{J_j-J_{j-1}}\le(36m/R)2^{-j}\) and
\(\norm{J_j}\le72m/R\) on the corresponding disks. The final radius
is \(R/2\).

For a differentiable complete system of idempotents \(P_a\), put
\(J=\sum_a P_a'P_a\). Right multiplication by \(P_a\) gives
\(JP_a=P_a'P_a\). Differentiating \(P_aP_b=\delta_{ab}P_a\) and
\(P_a^2=P_a\) gives \(P_aJ=-P_a'(I-P_a)\). Thus
\([J,P_a]=P_a'\) without any orthogonality assumption.
On the panel, use the comparison generator
\begin{equation}\label{eq:comparison}
 G_{\mathrm c}=\Omega A_N+J_N=G+J_N-J_{N-1}.
\end{equation}
Its commutator with \(P_{N,a}\) is \(P_{N,a}'\), so its exact
evolution transports the final ranges. The integrated change on one
panel is at most \(2\ell(36m/R)2^{-N}\le 2^{-N}\). Over the whole
interval, including the holes, the integrated change is at most
\(2\theta\), and the endpoint error is at most
\(2\theta\e^{M+2\theta}\).

\subsection{Forward scalar evolution and residual blocks}

Let \(W'=J_NW\) and \(W(c)=I\). Its inverse is the solution of
\((W^{-1})'=-W^{-1}J_N\) with the same center value. On
\(D(c,4\ell)\), the bounds on \(J_N\) and radial integration give
\(\norm{W},\norm{W^{-1}}\le \exp(4\ell\,72m/R)<2\).
Differentiation gives \(W(t)^{-1}P_{N,a}(t)W(t)=P_{N,a}(c)\).

Choose a single original eigenvalue branch \(\lambda_a\) in each
cluster. The weighted Riesz integral for
\((A_N-\lambda_a I)P_{N,a}\) uses the earlier contours, now of
radius \(b/8=g/4\), with an extra factor \(\zeta-\lambda_a\)
in the integrand. The contour length divided by \(2\pi\) is at most
\(mb/8\), the perturbed resolvent bound is \(32m/b\), and the extra
factor has modulus at most \(4mb+b/8\). Hence
\(\norm{(A_N-\lambda_a I)P_{N,a}}\le20m^3 b\) on the final disk.
In panel coordinates \(v=(t-c)/\ell\), put
\[
 D_a(v)=\Omega\ell\,W(t)^{-1}(A_N(t)-\lambda_a(t) I)
                        P_{N,a}(t)W(t).
\]
This matrix preserves the range of \(P_{N,a}(c)\) and vanishes on the
other ranges. Its bound on \(\abs{v}\le4\) is at most \(80m^3T_*\),
since \(\Omega R b=T_*\) and \(\ell\le R\). Evaluate the full
matrices \(V_a\) and \(V_a^{-1}\) given by
\(dV_a/dv=D_a V_a\) and \(V_a(0)=I\). Both have norm at most
\(\exp(240m^3T_*)\) on \(\abs{v}\le3\).
For \(t_\pm=c\pm\ell\), the exact comparison transition is
\begin{equation}\label{eq:forward}
 W(t_+)
 \left[
 \sum_a \exp\!\left(\Omega\int_{t_-}^{t_+}\lambda_a(t)\,dt\right)
       V_a(1)V_a(-1)^{-1}P_{N,a}(c)
 \right] W(t_-)^{-1}.
\end{equation}
To see this, conjugate by \(W\), which cancels \(J_N\) and leaves
an evolution on the fixed ranges. On each range the scalar part
commutes with the residual generator at all times and integrates
directly. Summing the transitions gives \eqref{eq:forward}. This
formula uses only full matrices in the original coordinates.

The scalar in \eqref{eq:forward} has magnitude at most one. Computing
an anchored scalar and its inverse separately could require numbers
with exponentially many magnitude bits. There is also a precision
issue in the forward formula. The sum of the norms of the operators
multiplying the scalars, including the outer frames, is bounded by
\(C_{\rm rec}=12m\exp(480m^3T_*)\). For a local budget
\(\nu_0=\theta/(Q+1)\), evaluate each scalar to error at most
\(\nu_0/(8C_{\rm rec})\). A readily computed power of two above
\(C_{\rm rec}\) can be used instead. A scalar may be replaced by zero
when it is certified below this stricter error. The number of extra
bits is polynomial. Other factors and intermediate matrix operations
are evaluated to sufficient guard precision using the same product
norm bounds. \Cref{app:arithmetic} proves that this gives a dyadic
panel transition at error at most \(\nu_0\) in polynomial bit work.

Multiply the panel transitions in order, using identities on the
holes. Exact multiplication of the dyadics has polynomial bit cost
because \(Q\) and their individual bit lengths are polynomial. An
exact panel transition has norm at most \(\exp(M(2\ell)+\eta_{\rm p})\),
where \(\eta_{\rm p}\) is its integrated generator change. An
approximate panel has this bound times \(\e^{\nu_0}\).
Telescoping the product incurs at most
\(Q\nu_0\e^{M+2\theta+Q\nu_0}\le\theta\e^{M+3\theta}\).
Adding the comparison error gives less than \(2^{-s}\).
Together with the certified input acquisition and arithmetic this
proves \cref{thm:matrix}.
\section{Collective dynamics and labelled joint readouts}\label{sec:collective}

Reducing a system to its symmetric states would discard information
needed for a labelled readout. For example, the identity channel on
\(\lvert01\rangle\) gives the outcome \(01\) with certainty, whereas
the average of this state and its swapped copy gives it with
probability \(1/2\). We instead represent the channel as an operator
commuting with the action of permutations. It still acts on every
state, and its output can be paired with asymmetric effects.

\subsection{A rational representation preserving adjoints}

Put \(q=d^2\) and \(\Nphys=d^n\). Use the single-site matrix units
as an orthonormal basis of Liouville space, the space of matrices
with the Hilbert--Schmidt inner product. Write \(E_{ab}\) for a
\(q\times q\) matrix unit acting on this space. For a table of
nonnegative integers \(\alpha=(\alpha_{ab})\) of sum \(n\), let
\(S_\alpha\) be the sum of the tensor words in the \(E_{ab}\) with
those counts. The invariant algebra \(\Alg\) consists of matrices
constant on simultaneous row and column permutation orbits. The
\(S_\alpha\) are its basis, of size
\[
 D=\binom{n+q^2-1}{q^2-1},\qquad
 \langle S_\alpha,S_\beta\rangle_{\rm F}
       =\delta_{\alpha\beta}g_\alpha,\qquad
 g_\alpha=\frac{n!}{\prod_{a,b}\alpha_{ab}!}.
\]
Here the Frobenius norm and inner product refer to matrices
representing superoperators. The identity coordinates \(e_I\)
equal one on counts supported on diagonal units and zero elsewhere.
The combinatorial structure is a matrix-unit version of the
invariant-operator representations of \cite[Appendix F]{abkl}.

For a fixed output tensor word of counts \(\nu\), the coefficient
of that word in \(S_\alpha S_\beta\) is
\[
 \sum_{t}\frac{\prod_{a,b}\nu_{ab}!}{\prod_{a,c,b}t_{acb}!},
 \quad
 \sum_b t_{acb}=\alpha_{ac},\qquad
 \sum_a t_{acb}=\beta_{cb},\qquad
 \sum_c t_{acb}=\nu_{ab}.
\]
This counts the choices of the intermediate index in
\(E_{ac}E_{cb}=E_{ab}\) at each site. The number of entries of
\(t\) is fixed for fixed \(d\), and the counts and factorials
have polynomial bit length. This proves polynomial-cost rational
arithmetic in \(\Alg\) without constructing any full tensor word.

Identify \(X\in\Alg\) with its coordinate vector, and let \(L_X\)
denote left multiplication by \(X\). Let \(F=\operatorname{diag}(g_\alpha)\)
be the Gram matrix of this coordinate basis. Its weighted adjoint
identity is \(L_{X^*}=F^{-1}L_X^*F\). The weighted operator norm of
\(L_X\) is exactly the physical operator norm of \(X\) on Liouville
space. The upper bound is \(\norm{XY}_{\rm F}\le\norm{X}\norm{Y}_{\rm F}\).
For equality, take \(Y\) to be the spectral projection of \(X^*X\)
for its largest eigenvalue. It is a polynomial in \(X^*X\), hence
belongs to the algebra, and attains the norm ratio.

An orthonormal coordinate system made by taking square roots of the
Gram weights can have irrational entries. Rounding the resulting
generator could destroy an exact normality identity. Instead write
each \(g_\alpha\) as a sum of integer squares using its binary
expansion. The power \(2^{2j}\) is one square and \(2^{2j+1}\) is
two copies of that square. Give each column of a matrix \(J\)
its own block of rows, containing these square roots of the binary
powers. Then \(J^*J=F\), using at most \(O(D(1+n\log q))\) rows.
Put \(K=F^{-1}J^*\). Thus \(KJ=I\) and \(JK\) is the orthogonal
projection onto the range of \(J\). The map
\begin{equation}\label{eq:embedding}
 X\longmapsto \mathsf X=J L_X K
\end{equation}
is rational and preserves products and adjoints exactly. It maps
the algebra identity to \(JK\) and vanishes on the orthogonal
complement of its range. On that range \(J\) is an isometry for
the \(F\)-weighted norm. Consequently \eqref{eq:embedding}
preserves the operator norm, normality and dissipativity.
For dissipativity, for example, the negative Hermitian part
of \(L_X\) is positive in the weighted norm because the
quadratic form on \(Y\) is the corresponding physical form
on each column of \(Y\).

\subsection{Compilation and its norm guarantee}

Apply \cref{thm:matrix} to \(\Omega\mathsf A+\mathsf B\).
This is an explicit polynomial input of polynomial dimension and
bit length, with the original bound \(M\). If \(\Phi\) is the
physical endpoint, the exact embedded propagator is
\((I-JK)+J L_\Phi K\), by the left multiplication equation.
Apply the computed propagator to \(Je_I\) and use \(K\)
to recover the coordinates of a rational approximation to
\(\Phi\). An ambient operator error \(\delta\) leads to physical
superoperator Frobenius error at most
\(\delta\norm{Je_I}=\Nphys\delta\), since
\(\norm{I}_{\rm F}=\Nphys\) on Liouville space.

For any difference \(T\) of superoperators on this system,
\begin{equation}\label{eq:diamond}
 \norm{T}_\diamond\le \Nphys\norm{T}_{2\to2}.
\end{equation}
To prove this, first apply \(T\otimes\Id\) to a rank-one
matrix \(uv^*\) of trace norm one, with \(u,v\) unit vectors
on system and reference. By Schmidt rank, the reference supports
on the left and on the right have dimensions at most \(\Nphys\)
each. The output has rank at most \(\Nphys^2\) and Hilbert--Schmidt
norm at most \(\norm{T}_{2\to2}\), since tensoring by the identity
does not enlarge the induced Hilbert norm. The rank bound gives
\eqref{eq:diamond} on this input. Singular value decomposition
and the triangle inequality give it on arbitrary inputs.
Thus choosing \(\delta\le\nu/\Nphys^2\) gives diamond error
\(\nu\) with only \(\lceil 2n\log_2 d\rceil\) extra bits.

For a list of rational durations \(a_j>0\) in a period, the map to
unit-interval time changes \(\Omega\) to \(a_j\Omega\) and the
additional term to \(a_j B\) after substitution. Apply the
construction to each supplied segment. The composed exact channels
have diamond norm one, as do all CPTP maps. This follows, for
example, from the trace-norm contractions of an isometric dilation
and a partial trace, also with a reference. If \(k_0\) segments
have individual errors at most \(\nu/(8k_0)\), telescoping
their product bounds the composition error by
\((\nu/8)\exp(\nu/8)<\nu/4\) for \(0<\nu\le1\).
The polynomial number of rational products may be performed
exactly: choose a common denominator for the entries of each
factor, so their denominator lengths add, and use the integer
structure constants. They may also be rounded as below.

For \(r\ge1\), compute \(\Phi^r\) by rounded binary powering.
An error of size at most \(\xi/\Nphys^3\) in every complex
coefficient of the orbit basis gives diamond rounding error
at most \(\xi\). Indeed, \(\sum_\alpha g_\alpha=\Nphys^4\),
so the Frobenius error is at most \(\xi/\Nphys\), and
\eqref{eq:diamond} applies. For successive squares at diamond
errors \(e_j\), submultiplicativity gives
\[
 e_{j+1}\le2e_j+e_j^2+\xi,\qquad e_0\le\xi.
\]
Let \(b_r=\lceil\log_2(r+1)\rceil\) and take
\(\xi=\nu/[64(b_r+1)4^{b_r+1}]\). Induction gives
\(e_j\le4^{j+1}\xi\) for \(0\le j<b_r\). These bounds are
below one. If \(E=\max_{j<b_r}e_j\), the product of at
most \(b_r\) selected factors has error at most
\(b_r E\e^{b_r E}\) before rounding the products, by telescoping.
Each product rounding error is amplified by at most
\(\e^{b_r E}\), giving an additional \(b_r\xi\e^{b_r E}\).
Their sum is less than \(\nu\). For \(r=0\) use the identity.
The extra precision is \(O(\log_2(r+1)+n\log d+\log(1/\nu))\)
bits for the coefficient rounding and period error targets.
All magnitude bits are polynomial as well: each orbit coefficient
is a single physical matrix entry, and an exact channel has
\(\norm{\Phi}_{2\to2}\le\sqrt{\Nphys}\) by trace-norm contraction.
Diamond closeness controls the approximate products in the same
manner. A single rounded multiplication has polynomial bit size
by the structure-constant formula. This proves the compilation
claim, including binary times in the form of repeated periods.

\subsection{From event queries to a joint sampler}

For a supplied product state \(\rho=\bigotimes_i\rho_i\) and
product effect \(E=\bigotimes_i E_i\), the coefficient of
\(x^\alpha\) in
\begin{equation}\label{eq:occupation-query}
 \prod_{i=1}^n
 \left(\sum_{a,b=1}^{q}
  \langle\vecop E_i,E_{ab}\vecop\rho_i\rangle\,x_{ab}\right)
\end{equation}
equals \(\langle\vecop E,S_\alpha\vecop\rho\rangle\).
A dynamic program multiplying the linear factors tracks
the \(q^2\) occupation counts. It uses at most \((n+1)^{q^2}\)
states. With a common denominator for each site's factor,
denominator bit lengths add, and the total number of word
summands has logarithm \(O(n\log q)\). Hence the rational
contraction against the compiled channel is polynomial to
compute exactly. Its real part evaluates the event within
\(\nu\) for a map of diamond error \(\nu\).
The same contraction can handle supplied rational
matrix-product states and effects by maintaining their bond
indices in addition to the counts. For this variant the
representations are supplied and assumed to be valid.

For sampling, at each stage compare the masses of the
extensions of the observed prefix. Identity effects at the
unmeasured sites give the required events in
\eqref{eq:occupation-query}. Write \(\widehat\rho\) for the
Hermitian part of the approximate output; it is within
\(\nu\) in trace norm of the exact state. For each fixed
depth the whole set of prefix effects is a POVM, so the
sum of absolute errors of all its estimated masses is at
most \(\nu\). The algorithm uses this bound while evaluating
only masses along its sampling path.

At a prefix of true mass \(p>0\), let \(a_j\) be its true
child masses, \(b_j\) the estimates after clamping below at
zero, and \(D_b=\sum_j b_j\). If \(D_b>0\), conditional
sampling uses probabilities \(b_j/D_b\). The elementary bound
\[
 p\sum_j\abs{a_j/p-b_j/D_b}
 \le \sum_j\abs{a_j-b_j}+\abs{p-D_b}
 \le 2\sum_j\abs{a_j-b_j}
\]
follows from the triangle inequality. If \(D_b=0\), choose
any conditional: the left side is at most \(2p\), which
equals the last bound. Clamping cannot increase the absolute
mass error. To compare the sampled string with the true string,
maximally couple the two conditionals as long as their
prefixes match. The common probability reaching a prefix is
at most \(p\). Summing the bound divided by two over all
prefixes at a depth thus costs at most \(\nu\), and the
total variation discrepancy over \(n\) depths is at most
\(n\nu\).

Choose \(\nu\le 2^{-s}/(2n)\). To implement each categorical
draw with bounded running time, round its cumulative
probabilities down to a dyadic grid, leaving zero and one fixed.
For \(k_i\) listed outcomes, a grid of spacing at most
\(2^{-s}/(2nk_i)\) incurs total variation at most
\(2^{-s}/(2n)\) at that depth. The needed coins and bit work
are polynomial, and a second successive coupling gives
total error at most \(2^{-s}\). This argument never requires
a lower bound on a nonzero prefix probability. It completes
the proof of \cref{thm:collective}.

\subsection{An interacting example}

On qubits let \(J_a=\sum_{i=1}^n\sigma_a^{(i)}\) and
\[
 H(t)=J_x+tJ_z^2/n,\qquad
 A(t)=-\ii C_{H(t)}-\gamma C_{H(t)}^2,\qquad
 C_H(X)=[H,X],\qquad \gamma\ge0 .
\]
This is a transverse field driving a collective pair interaction.
For \(n\ge2\) the interaction and field do not commute.
The commutator \(C_H\) of a Hermitian matrix is self-adjoint in
Hilbert--Schmidt norm. Therefore \(A(t)\) is normal and dissipative.
Its dephasing is the Lindblad term with jump \(H(t)\) and
rate \(2\gamma\). Both \(\gamma\) and the principal rate can
be large binary rationals. An identical local Lindblad term
of induced norm at most \(c_0\) at each site can be included
in \(B\), with \(M\le nc_0\) by tensor amplification of
the Hilbert induced norm and the triangle inequality.
It can be nonunital and need not act within the instantaneous
spectral ranges of \(A\).
To obtain the input coefficients, form left and right
actions of the collective sums using sums of single-site
actions and evaluate the displayed polynomial expressions
using the algebra multiplication. This gives an explicit
compact input even if each measurement apparatus uses
a different local basis. The same representation works with
a fixed number of exchangeable species by taking the product
of their occupation algebras.
\section{A local dissipative hardness boundary}\label{sec:hardness}

We prove \cref{thm:hard} by building a symmetric stochastic walk
whose states are successive configurations of a reversible computer.
The computation alone is unsuitable for reading the answer at a
fixed time, since most visited configurations may precede the
answer. A reversible counter appended after termination makes the
answer occupy almost all the stationary mass. The argument uses
the same count of configurations both to control this mass and to
bound the time to reach it.

\subsection{Finite reversible computation}

Given a quantified Boolean formula \(x\), write a delimited tape
word \(w\) containing \(x\), a zero output bit at a fixed address,
and enough padding for a fixed polynomial-space decider. On
well-formed words define a function which preserves the word
except for toggling that bit by the decision of \(x\). On
malformed words define the identity. The test of form can include
a specified polynomial lower bound on the padding length. This
is a length-preserving involution, computable deterministically
using the delimited tape. A constant number of symbol tracks
can hold the input, workspace, and marker information. The
deterministic computation can erase its scratch tracks at the
end and place the head at the right delimiter, with a final
head move into its final state.

We invoke the bijective-function case of Lange, McKenzie and
Tapp \cite[Theorem 3.1 and its proof]{lmt}. Their construction for
a bijection computable in input-length space gives a reversible
one-head machine whose only work tape is its delimited input tape.
Moves and stationary writes are separated, and the forward map
on configurations is a partial injection. The padding just
described makes the space bound applicable. Their simulation
ends when the simulated edge end involves the deterministic final
state. Its representation of an edge end stores the head at the
relevant configuration or an adjacent cell. With the terminal move
specified above, the reversible terminal head is thus at one of a
fixed number of positions next to the right delimiter, with a
finite terminal control tag and the function value on the tape.
The output bit is away from these positions. This use of the
bijective theorem preserves the input and permits a bounded tape.

Represent a tape symbol and a tape symbol marked with a head
and its control state as local basis symbols. A stationary write
is a one-site rewrite. A right move, for example, replaces
\((q,a)b\) by \(a(q',b)\), where \((q,a)\) marks the current
head. Listing the finitely many possible \(b\) gives a finite
set of two-site rules for this move. Left moves have the
reflected form. The one-head sector is invariant, and the
local rewrites there implement the reversible partial injection.
Include the machine's boundary cells in the first \(N_0\) cells.
Listing work rules only on that segment leaves the prescribed
trajectory intact, and restricting a partial injection preserves
injectivity. There are at most \(D_0^{N_0}\)
work configurations for a fixed alphabet bound \(D_0\ge2\),
including head symbols.

\subsection{A counter with a reversible stopping rule}

Append a \(b_0\)-bit counter with left and right markers,
initially all zero. No work transition changes any counter
cell. From each available terminal head tag and position,
start a fresh right-moving route that keeps the terminal tag.
It moves right to the right counter marker leaving the
underlying symbols unchanged. The route label also remembers
its start type, so a first route state can be entered only
from its prescribed terminal state. Ordinary route moves occur
only starting at or to the right of the route's start cell,
and increase the position. Thus the route has one predecessor
at each step.

At the right marker enter a return state \(R\) at the last
counter bit. In state \(R\) move left across a zero without
changing it. At the left marker start the right-going carry
state \(C\). In state \(C\) at a 1, write 0 and move right,
remaining in \(C\). In state \(C\) at a 0, write 1 and
move left in state \(R\). If the carry reaches the right
marker, stop in a fresh state. Each new control state keeps
the finite route tag. These steps use the same one-site and
nearest-neighbor rewrites as the work machine. During a return after a
turn, the already visited low bits are zero. The successive
carry starts at the left marker therefore display all \(2^{b_0}\)
counter values, followed by a halt after overflow.

To verify inverse uniqueness, a state \(C\) at a counter
cell is entered from a written 0 on its left or from the
left marker. To reverse a state \(R\), the bit just left
behind to its right determines the predecessor. A 1 came
from the carry turning left, and a 0 came from a continuing
return. The entry at the rightmost cell comes only from the
tagged route at the right marker. The marker start and the
overflow stop have unique predecessors by the same rules.
The control labels distinguish all work-to-route connections.
The combined forward map has indegree and outdegree at
most one in the one-head sector. Starting from the supplied
input, it reaches a halt, so its entire undirected component
is a path. Any predecessor segment of the starting
configuration also belongs to the work part with frozen
counter. This verifies that it cannot increase the bound
of \(D_0^{N_0}\) on work states in the component.

The output bit is fixed at the correct value on all the
route and counter steps. It can be measured by a single-site
projector onto the accepting output-bit symbols. With the
output symbol and scratch tracks fixed there at termination
and the terminal head to its right, the projector may be
taken to be the single headless accepting basis symbol.
Choose \(b_0=\lceil\log_2 D_0\rceil N_0+6\). Then under the
uniform law on the path the incorrect-output mass is at most
\(D_0^{N_0}/2^{b_0}\le1/64\). The total chain length \(n\),
including the cutoffs and counter, is polynomial in \(\abs{x}\).

\subsection{Lindblad realization and readout time}

For a rewrite of a local string \(a\) to \(b\), use the jump
\(V=\lvert b\rangle\langle a\rvert\) and \(V^*\), both with
rate one. The contribution to the generator is
\(\mathcal D_V+\mathcal D_{V^*}\), where
\(\mathcal D_V(X)=VXV^*-\{V^*V,X\}/2\).
The two sandwich maps are Hilbert--Schmidt adjoints of
one another, and the total anticommutator is self-adjoint
as a superoperator. The contribution annihilates the identity.
Its Dirichlet form is
\[
 \langle X,(\mathcal D_V+\mathcal D_{V^*})(X)\rangle_{\rm HS}
   =-\tfrac12\bigl(\norm{[V,X]}_2^2+\norm{[V^*,X]}_2^2\bigr),
\]
by expansion and cyclicity of the trace. Thus the generator
is self-adjoint and dissipative with no Hamiltonian term,
and its forward evolution is unital and CPTP. The diagonal
entries evolve by a classical rate-one walk along the edges of the
configuration path. Each rule has fixed-size rational data,
and there are constantly many per bond.

If the path has \(L\ge2\) vertices, the nonzero eigenvalues
of the negative walk generator are
\(2(1-\cos(k\pi/L))\), \(1\le k<L\).
Indeed, the vectors with entries
\(\cos(k\pi(j+1/2)/L)\), \(0\le j<L\), satisfy the
second-difference eigenvalue equation with reflecting
endpoints and give \(L\) distinct modes including the constant
one. The gap is at least \(4/L^2\) by the chord bound for sine.
From a point start, \(\ell^2\) contraction on the orthogonal
complement of constants and the \(\ell^2\)-to-\(\ell^1\) bound
give
\[
 \TV(p_T,\mathrm{unif})\le \tfrac12\sqrt L\,\e^{-4T/L^2}.
\]
Enlarge \(D_0\), if necessary before setting the counter
length, to bound the full local alphabet. Take a fixed
integer \(c_0\) with \(L\le D_0^n\le2^{c_0n}\) and prescribe
\(T=(c_0n+10)2^{2c_0n}\). Its \(O(n)\) bits can be written
in polynomial time. The displayed bound is below \(1/64\).
Hence the readout at \(T\) has probability at most \(1/32\)
on a no-instance and at least \(31/32\) on a yes-instance.
This proves the hardness of additive estimation stated in
\cref{thm:hard}. A joint sampler at total variation \(1/4\)
would decide the instance with error at most \(9/32<1/3\)
by reading the output site. The inclusion
\(\mathsf{BPP}\subseteq\mathsf{PSPACE}\) then gives the
claimed consequence.

\subsection{What the hardness proof uses}

Wocjan's reversible computation orbit
\cite[Theorems 1--2 and Section 4]{wocjan} already gives a
closely related dissipative obstruction. Replacing each
clock move there by its forward and reverse jumps gives a
rate-one configuration cycle with uniform stationary law.
The output has zero mass on a rejecting cycle and mass
\(1/2\) on an accepting cycle. The cycle gap is of order its
inverse squared length, so a known binary-exponential time
gives fixed-error separation. The clock move in that
construction is supported on at most five tensor factors.
Here the single tape gives spatial nearest-neighbor support.
Earlier succinct Markov-chain hardness
\cite[Theorem 3 and Section 5]{bbm} uses a different input
representation and a mixing test as the output.
The present comparison leaves open prediction at polynomial
numerical times for generic local generators. It uses a
designated invariant component and requires no
size-independent mixing gap or primitivity.
\section{A certified narrow crossing}\label{sec:example}

Consider a qubit with Pauli matrices \(X,Z\) and Hamiltonian
\(H_\eta(t)=(t-\tfrac12)Z+\eta gX\). Prepare \(\lvert0\rangle\)
at \(t=0\) and measure \(Z\) at \(t=1\). In addition to
coherent evolution at rate \(\Omega\), let the moving energy
axis cause dephasing:
\begin{equation}\label{eq:crossing}
 \dot\rho=\Omega\left(-\ii[H_\eta,\rho]
                  -\frac{\gamma}{\eta}
                    [H_\eta,[H_\eta,\rho]]\right).
\end{equation}
This is a normal Lindblad path in Hilbert--Schmidt coordinates.
Choose \(\eta=2^{-80}\), \(g=1/2\), and
\(\Omega=\eta^{-2}=2^{160}\). The minimum Hamiltonian gap
is \(2g\eta=2^{-80}\). The integral of the operator norm
of the dissipative term in \eqref{eq:crossing} is
\[
 \frac{\gamma\Omega}{\eta}\bigl(\tfrac13+4g^2\eta^2\bigr),
\]
which is approximately \(2^{240}/12\) when \(\gamma=1/4\).
Even at these scales the probability at the finite terminal
time distinguishes the two settings in \cref{tab:crossing}.

\begin{table}[!ht]
\centering
\begin{tabular}{@{}cl@{}}
\toprule
Rescaled dephasing \(\gamma\) &
Certified probability of \(\lvert0\rangle\) at \(t=1\)\\
\midrule
\(0\)   & \([0.45569,\ 0.45619]\)\\
\(1/4\) & \([0.49163,\ 0.49212]\)\\
\bottomrule
\end{tabular}
\caption{The readout increases by at least \(0.03544\)
between the two settings, with the initial state, drive and
readout fixed.}\label{tab:crossing}
\end{table}

In the crossing coordinate \(u=(t-\tfrac12)/\eta\), the
generator is independent of \(\eta\) and the endpoints are
\(\pm 2^{79}\). Most of this interval can be handled
analytically: away from the crossing, the instantaneous energy
axis varies slowly and the generator is invertible on its
transverse plane. The tail bound in \cref{app:certificate}
uses this inverse to integrate by parts, with a cubic decay
in the cutoff. It then suffices to integrate on \([-16,16]\).
The reported intervals come from exact dyadic residual bounds
on that finite interval and the analytic tail estimate. The
certificate and its short reproduction code accompany the
source.

At \(\gamma=0\) the finite-time evolution has a representation
in terms of parabolic cylinder functions \cite{vitanov}.
For nonzero dephasing the explicit
rescaling and tail argument already give a matched finite-error
method for this family. With the stated cubic tail bound,
a straightforward request for error \(\epsilon\) needs
an interval of radius \(O(\epsilon^{-1/3})\) in the
rescaled variable. The general theorem covers arbitrary
supplied rational normal paths and obtains its local
coordinates from the input. The small calculation here
certifies the physical readout for this example. It uses
the special crossing coordinate and provides no runtime
benchmark for the general construction.
\section{Scope and limitations}\label{sec:discussion}

\paragraph{Normality and forward contraction.}
Normality is used for the real spectral projection bound
before the transport iteration. The corrected projections
can be oblique. Dissipativity controls forward endpoint
errors through Duhamel's formula and keeps every forward
scalar exponential in the unit disk. A polynomial bound
for a general binary-strength nonnormal principal path
would need another way to handle poorly conditioned
projections. For instance
\[
 A_\epsilon=\begin{pmatrix}-1&1\\0&-1-\epsilon\end{pmatrix},
 \qquad \epsilon>0,
\]
is uniformly strictly dissipative, but the spectral projection
onto \(-1\) has norm \(\sqrt{1+\epsilon^{-2}}\). This can be
exponentially large in the bits of \(\epsilon\). Its constant
matrix exponential can still be computed by contractive
scaling and squaring. The example identifies a failure of
the projection estimate used here.

\paragraph{Exact input and model accuracy.}
The bit theorem computes the response of the supplied model.
A physical calibration can require additional precision as
the rate grows. In the example of Hamiltonians
\(H_\beta=\operatorname{diag}(0,\beta)\) with
\(\abs{\beta}\le\delta\), the unknown unitary entry ranges
over a unit-circle arc of angular half-width \(\Omega\delta\).
The least possible worst-case operator error of a predicted
matrix is \(\sin(\min(\Omega\delta,\pi/2))\). Before a
semicircle the disk centered at the real midpoint of the
two endpoint phases is optimal by their chord length.
Once the arc contains antipodal points, the unit disk is
optimal. Keeping the known first entry exact attains the
scalar optimum. For two CPTP evolutions with different
generators, Duhamel's formula instead gives the upper
bound \(\int\norm{\Gen-\widetilde{\Gen}}_\diamond\) on
the channel discrepancy. A coherent calibration error
\(\Delta H\) can therefore cost \(2\Omega\int\norm{\Delta H}\).
A systematic period error can accumulate through
repetition. These effects concern the physical input
contract and are separate from the cost of evaluating a
known rational model.

\paragraph{Representation size and time.}
For the collective theorem, the on-site dimension is fixed
and the generator belongs exactly to a supplied algebra.
Its occupation dimension grows as a polynomial of degree
\(d^4-1\), even before the rational enlargement.
This yields a complexity guarantee. Practical scaling at
large site counts would require an implementation and
a more economical choice of representation for particular
models. The estimate for the additional arbitrary
perturbation charges its numerical norm bound. The local
hardness theorem already applies with zero additional
perturbation and an autonomous normal principal generator,
where the obstacle is the succinct representation of the
postulated input. It leaves open tractability for broader
physically local classes at shorter times or under
quantitative mixing and additional structure.
\section*{Acknowledgements and AI use}
The mathematical ideas, constructions, proofs, and manuscript were developed by GPT-6 Astra, with additional AI assistance for review. Human input was minimal and consisted primarily of setting the research objectives and providing occasional feedback.
\appendix
\section{Spectral disks and the certified mesh}\label{app:disks}

\subsection{Squarefree reduction and bounded algebraic valency}

Write \(A=P/a\), with \(P\) polynomial and \(a(t)>0\) on \([0,1]\).
To obtain this form, reduce the individual entry denominators first.
If \(d_0\) is their product, take \(a=d_0\overline d_0\), where the
bar conjugates coefficients, and multiply the corresponding polynomial
numerator by \(\overline d_0\). These operations have polynomial degree
and bit cost. Write \(p=\deg P\) and \(p_a=\deg a\). The identity
\([P,P^\sharp]=0\), with \(\sharp\) denoting coefficientwise adjoint,
holds as a polynomial identity since it holds on the real interval.
In particular, \(P(t)\) is normal at every real \(t\).

Let \(f(t,x)\) be the monic squarefree part in \(x\) of
\(\det(xI-P(t))\) over \(\Q(\ii)(t)\), and let \(r=\deg_x f\).
The polynomial ring \(\Q(\ii)[t]\) is integrally closed, so the
coefficients of this monic factor are polynomial. The root bound
\(\abs{\mu}\le\norm{P(t)}=O((1+\abs{t})^p)\) shows that the
coefficient of \(x^{r-j}\) has degree at most \(jp\).
In particular \(\Delta=\disc_x f\) is nonzero, of degree at most
\(k=r(r-1)p\). Use \(\Delta=1\) if \(r=1\).
Characteristic coefficients can be computed by determinant
interpolation. The squarefree part can be computed by the monic
gcd with the derivative and exact division. The subresultant
minors giving the gcd have order at most \(2m\). After clearing the
input denominators, their degrees and logarithmic coefficient
heights are polynomial by the determinant expansion. The same
bounds hold for the normalized ratios and the monic quotient from
polynomial division. This gives polynomial bit work on all the
polynomials used below, including the discriminant. For real
nonexceptional \(t\), normality gives \(f(t,P(t))=0\). This is again
a polynomial identity.

On a discriminant-free disk \(D(c,h)\) centered on the real axis,
the \(r\) distinct roots \(\mu_j(t)\) of \(f(t,\cdot)\) have
holomorphic labels. The implicit function theorem gives local labels,
and continuation around the simply connected disk makes them global.
The projection \(\Pi_j(t)\) is the polynomial in \(P(t)\) obtained
by evaluating \(f(t,x)/(x-\mu_j(t))\) and dividing the result by
\(f_x(t,\mu_j(t))\). The annihilator identity and polynomial
interpolation show that these are complete disjoint idempotents.
On real \(t\), they are the orthogonal spectral projections,
including full eigenspaces for permanent multiplicities.

For unit vectors \(u,v\), the scalar \(u^*\Pi_j(t)v\) satisfies an
algebraic equation. In detail, let \(S(t,x)\) denote the scalar
compression of the polynomial divided difference of \(f(t,\cdot)\)
at \(P(t),x\). The equation is
\[
 \Res_x\!\big(f(t,x),y f_x(t,x)-S(t,x)\big)=0.
\]
The coefficient of the highest \(y\)-power is, up to sign, \(\Delta\).
For fixed \(y\) the degree in \(t\) is at most \(k\). Indeed the
resultant is the product over all \(r\) roots, and the divided
difference and derivative have weighted degree at most \((r-1)p\)
when \(t\) has weight 1 and \(x\) weight \(p\). Evaluation at the
roots therefore gives the claimed degree from growth at infinity.
Choose an irreducible factor vanishing on the branch. For a
nonconstant branch its specialization at any fixed \(y\) is a
nonzero polynomial in \(t\), since an identically zero
specialization would give a factor \(y-y_0\). Thus the scalar
function takes each value at most \(k\) times, counting
multiplicities.

We use the following fixed-ratio consequence of the algebraic
Bernstein inequalities of Roytwarf and Yomdin
\cite[Theorem 3.3.1, Corollary 3.3.2 and Proposition 2.1.5]{royyom}.
For a branch \(F\) holomorphic on \(D(c,h)\), whose irreducible
equation has degree at most \(k\) in \(t\),
\begin{equation}\label{eq:bernstein-valency}
 \sup_{D(c,h/2)}\abs{F}
 \ \le\ \exp(C_0(1+k))\,
             \sup_{[c-h/4,c+h/4]}\abs{F}.
\end{equation}
The cited disk Bernstein bounds at fixed concentric ratios have
logarithm \(O(1+k)\). The segment comparison in Proposition 2.1.5
uses the disk bound at fixed ratios, again with logarithm
\(O(1+k)\). One may use an outer closed disk of radius \(7h/8\)
throughout to meet the boundary continuity hypothesis. For constant
functions the inequality holds directly. Applied to the scalar
compressions of \(\Pi_j\), \eqref{eq:bernstein-valency} gives the
complex bound \(\exp(C_0(1+k))\). On the comparison segment a
sum of any of the \(\Pi_j\) still has norm at most 1. On the
half-radius disk its norm is at most \(m\exp(C_0(1+k))\).

Here is the shrinking step that makes this large intermediate bound
usable. Rescale the real segment to \([-1,1]\). A scalar
compression \(F\) of a projector sum is holomorphic and bounded by
\(H=m\exp(C_0(1+k))\) on \(\abs{z}<2\). The ellipse parametrized
by \(z=(w+w^{-1})/2\) with \(\abs{w}=2\) lies in this disk.
The Laurent coefficient bound gives Chebyshev coefficients
\(\abs{a_j}\le2H\,2^{-j}\). The truncation to degree
\(K=\max(4,\lceil\log_2(256H)\rceil+4)\) has norm at most
\(1+2H\,2^{-K}\) on the segment. The same change of variables and
the maximum modulus principle bound a degree \(K\) polynomial
at \(z\) outside the segment by its segment norm times
\(\abs{z+\sqrt{z^2-1}}^K\), taking the quadratic root of modulus
at least 1. On \(\abs{z}\le1/(4K)\) this factor is at most
\(\exp(1/4)\), by containment in an ellipse of semiminor axis
\(1/(4K)\). The Chebyshev tail there is bounded by
\(2H\sum_{j>K}2^{-j}\exp(j/(4K))<1/10\).
The total is less than 2. Taking all unit-vector compressions
gives the same operator bound for every projector sum.

For gaps of \(P\), the polynomial
\(y^{-r}\Res_x(f(t,x),f(t,x+y))\) is the product of the
\(r(r-1)\) ordered-difference factors. Its \(t\)-degree is at
most \(k\), by the same growth bound. Hence a nonconstant gap
is at most \(k\)-valent and is holomorphic and nonvanishing on
the disk. Hayman's distortion theorem, in the form stated in
\cite[Theorem 3.1]{friedyom}, bounds its center-normalized
modulus at \(\rho=\abs{t-c}/h\) between
\(((1-\rho)/(1+\rho))^{2k}\) and its reciprocal. Constant gaps
already meet the desired bound. The eigenvalues of \(A\) on a
disk avoiding the roots of \(a\) are \(\lambda_j=\mu_j/a\), with
the same projections. Factoring \(a\) shows that
\(\abs{a(t)/a(c)}\) is between \((1-\rho)^{p_a}\) and
\((1+\rho)^{p_a}\). Thus for
\begin{equation}\label{eq:radius}
 \kappa=1+k+m+p_a,\qquad R\le h/(C\kappa),
\end{equation}
with an effective absolute integer \(C\), all projector sums
have norm at most 2 and the gap moduli for \(A\) lie between
one half and twice their center values. The required constant
is uniform in the coefficient heights.

\subsection{Root isolation and panel count}

\begin{lemma}\label{lem:mesh}
For every rational \(0<\theta<1/2\) the mesh used in
\cref{sec:propagation} can be obtained in polynomial bit work and
storage, with \(s\) replaced by the encoding length of \(\theta\).
On each acquired disk a rational bound for \(\norm{A}\) can be
computed whose logarithm is polynomial in the charged parameters.
\end{lemma}
\begin{proof}
Take the squarefree part of \(\Delta\overline\Delta\,a\) as the
root polynomial for the mesh. It has real rational coefficients
and polynomial degree and height after denominators are cleared.
If it is constant, take the distance to its root set to be
infinite. A degree \(D\) integer polynomial of height at most
\(2^L\) has all roots in a disk of radius \(1+2^L\).
For the squarefree case, its discriminant is a nonzero integer.
The product formula for that discriminant, with every other
distance bounded by twice the root radius, gives a lower bound
\(2^{-\Poly(D,L)}\) on the minimum separation. Applying this
argument after adjoining \(t(t-1)\) and taking the squarefree
part also separates exterior real roots from the interval.
Conjugate-root separation bounds the magnitude of each nonreal
root's imaginary part below by \(2^{-\Poly(D,L)}\).

We use univariate root approximation with polynomial bit cost.
In \cite[Theorem 2.1.1 and Corollary 2.1.2]{pan}, for a polynomial
of degree \(D\) scaled to have roots in the unit disk, accuracy
\(2\,2^{-b/D}\) for all roots is available in bit cost polynomial
in \(D,b\) and the coefficient input length. The preceding
root bound gives the scaling by a binary power of two with
polynomial length. The separation bound lets us isolate each
distinct root in a disjoint disk. For a real polynomial the
conjugate-root bound distinguishes the real roots, with the
location relative to endpoints certified by the separation
bound and exact tests at 0 and 1. This supplies certified
enclosures at every polynomial bit precision used here.

The same reasoning for the denominator, which has no real root
on the interval, bounds its modulus there below by its leading
coefficient times the product of the lower bounds for its
distances to roots, counting multiplicity. The polynomial
coefficient sum for \(P\) then gives a dyadic \(L_A\ge1\)
bounding \(\norm{A}\) on \([0,1]\) with polynomial logarithm.
For each real discriminant root in \([0,1]\), insert a small
dyadic interval. For example, choose a dyadic grid spacing less
than a fixed fraction of the separation bound and less than
\(\theta/[16(\deg\Delta+1)(1+\Omega L_A+M)]\).
Approximate each root to that spacing and cover it by grid
intervals with a margin of at least one spacing on each side,
truncating at the original endpoints. The intervals can be
disjoint and have the length bound in \cref{sec:propagation}.
Their bit lengths and inverse margin logarithms are polynomial.
The residual intervals, including their endpoints, now have a
known positive lower bound \(2^{-\Poly}\) on distance to the
entire root set.

Bisect each residual interval. At a candidate center \(c\)
use a certified lower estimate in \([h/2,h]\) of
\(h=\min(1,\operatorname{dist}(c,\{\Delta a=0\}))\).
The lower distance bound and the root enclosures make such
estimates polynomial to compute. Accept when
\(R=1024m\ell\) satisfies \eqref{eq:radius} with that estimate
in place of \(h\), and when \(R\le1/(8\max(1,(\deg B)^2))\).
The uniform positive lower distance bound gives polynomial
maximum depth. At coarse scales, the number of intervals
whose lengths exceed the polynomial degree-dependent caps
is polynomial. At each finer scale a rejected interval must
lie within \(O(m\kappa)\) interval lengths of the real part of
a root. In a fixed residual interval at fixed depth the
candidate centers are evenly spaced. Each root can thus
account for only \(O(m\kappa)\) rejections at that depth.
There are polynomially many roots, residual intervals and
depths, so the subdivision tree has polynomial size.

By the real Markov polynomial inequality on \([0,1]\),
\(\sup_{[0,1]}\norm{B^{(j)}}\le
  (2\max(1,(\deg B)^2))^j M\). To apply it to a complex
compression, rotate the derivative value to be real and
apply the inequality to the real part, then take the
supremum over compressions and iterate. Taylor expansion at the
center and the cap on \(R\) give \(\sup_{D(c,R)}\norm{B}\le2M\).
Finally the coefficient sum for \(P\) on \(\abs{t}\le2\)
and \(\abs{a(c)}\) with its relative disk bound give the
claimed complex norm estimate for \(A\).
\end{proof}

The normality and norm promises for an explicit input can also
be checked exactly. Normality is the polynomial commutator
identity after denominator clearing. For any Hermitian polynomial
matrix \(C(t)\), positive semidefiniteness is equivalent to
nonnegative coefficients of \(\det(xI+C(t))\) at each real \(t\).
One direction follows from the eigenvalues. In the other direction
a negative eigenvalue would give a positive real root of a monic
polynomial with nonnegative coefficients. Apply univariate real
root and sign isolation to the coefficients, with
\(C=-P-P^\sharp\) and \(C=M^2 I-B^\sharp B\).
\section{Finite-bit construction of local transitions}\label{app:arithmetic}

This appendix proves the numerical claims used in
\cref{sec:propagation}. A jet of order \(k\) is the list of the first
\(k+1\) Taylor coefficients. We compute with finite jets only.
On an acquired disk, let \(\Lambda\ge1\) be the complex norm
bound for \(A\) from \cref{lem:mesh}. The center roots can be computed
to any required precision with the algorithm used in that lemma,
now applied to the simple-root polynomial \(f(c,\cdot)\).
Separation for its complex rational coefficients follows from
the nonzero discriminant after clearing denominators to Gaussian
integers. The scaling, root bound and inverse separation have
polynomial logarithms. Thus enclosures disjoint at scale
\(\min(b/100,\text{separation}/8)\) can be obtained and divided by
the known \(a(c)>0\), tightening the precision to account for
this divisor. The labels of these enclosed roots specify the jets
throughout the disk.

\subsection{Rational contours and projector coefficients}

Use the variable \(\tau=(t-c)/R\) for the transport recursion.
For \(0\le j\le N\), the order-\(k\) coefficient of \(A_j\)
has norm at most \(2^k(\Lambda+(2M+72m/R)/\Omega)\), by the
analytic bounds on \(D(c,R/2)\). The logs of these bounds, of
\(R^{-1}\), and of \(b\) and \(b^{-1}\) are polynomial in all
charged parameters for polynomial \(k\).

We need jets of spectral projectors of \(A_j\), which may be
nonnormal. For each cluster use the union of closed squares of
half-side \(b/8\) centered at its rational center approximations,
and take the oriented boundary. Sorting the horizontal and vertical
edge coordinates gives a rational grid. Retain edges separating
covered from uncovered cells, with the covered cell on the left.
All lengths total \(O(mb)\), and the number of segments is polynomial.
Every point on the boundary is at distance at least \(b/10\)
from all exact selected eigenvalues, and at least \(b/2\) from
unselected ones by the center gap bound. The contour may also
have oppositely oriented boundaries of holes. Normality of
\(A(c)\) bounds its resolvent by the inverse spectral distance.
The perturbation bound in \cref{sec:propagation} and the Neumann
series keep all the resolvents for \(A_j(c)\) bounded by \(C_1/b\)
in the complex \(b/100\)-neighborhood of the contour, for a
fixed absolute \(C_1\). The same bounds, with a larger constant,
allow center arithmetic errors of norm at most \(b/1000\).
The contour encloses the same perturbed cluster as in the
analytic construction, by homotopy. It also remains valid in
some neighborhood of \(c\), which is sufficient for its jet.

If \(C(\tau)=\sum_{k=0}^{q_0}C_k\tau^k\) is a jet of \(A_j\),
the resolvent coefficients about \(\tau=0\) satisfy
\begin{equation}\label{eq:resolvent-recurrence}
 R_0(\zeta)=(\zeta I-C_0)^{-1},\qquad
 R_k(\zeta)=R_0(\zeta)\sum_{h=1}^k C_h R_{k-h}(\zeta).
\end{equation}
The projector coefficient of order \(k\) is the integral of
\(R_k\) along this contour divided by \(2\pi\ii\).
Let \(K_0\ge 2\) bound the coefficient norms and center
resolvent norm in the contour neighborhood. Induction in
\eqref{eq:resolvent-recurrence} gives
\(\norm{R_k}\le(2K_0^2)^{k+1}\). Subdivide the straight edges
to lengths at most \(b/200\). This gives polynomially many
segments, since the total length is \(O(mb)\).
Every \(R_k(\zeta)\) is holomorphic on a radius-\(b/100\)
disk about each midpoint. Its Taylor coefficients in \(\zeta\)
can be computed jointly with the \(\tau\) coefficients.
For \(R_0\), expand the inverse around the midpoint using the
geometric matrix series. Higher coefficients follow from
\eqref{eq:resolvent-recurrence} by bivariate truncated
convolution. Termwise integration over each segment gives the
quadrature. The ratio of the half-segment length to the disk
radius is at most \(1/4\). Cauchy's bound and the summed
segment lengths show that an absolute quadrature error
\(\delta\) needs order only
\[
 O\bigl(1+\log^+(\delta^{-1})+\abs{\log b}+
            (q_0+1)\log K_0+\log(m+1)\bigr).
\]
The factor \(1/(2\pi\ii)\) is computed to the same guarded
accuracy, for example by convergent arctangent series at
fixed arguments.

For precision through the iteration, one can bound the
conditioning of the exact integrated jet map independently
of the quadrature order. If two coefficient lists differ in
each entry of the list by matrix norm at most \(\xi\), and the
center change is below the allowed margin, the resolvent
identity in the truncated ring is
\(R-\widetilde R=R(C-\widetilde C)\widetilde R\). Enlarge
\(K_0\) to bound both lists and resolvents. The difference in
each resolvent coefficient is at most
\((q_0+1)^2(2K_0^2)^{2(q_0+1)}\xi\)
uniformly along the contour. Multiplication by the contour
length divided by \(2\pi\) bounds the projector Lipschitz
constant. Its logarithm is polynomial. Derivatives in \(t\)
consume one extra order and multiply by \((k+1)/R\).
Products of jets are finite convolutions, whose magnitude
and Lipschitz bounds have polynomial logarithms by Cauchy
and the coefficient count. A triangular array starting at
order \(L+N+1\) therefore computes all connection and projector
jets needed through order \(L\).

To implement a quadrature at a given tolerance, one can first
perform rational elimination at each segment midpoint and
round the inverse, using the center resolvent bound. The Taylor
coefficients in the contour variable are bounded by
\((100/b)^h(2K_0^2)^{k+1}\) at order \((h,k)\).
The geometric-series powers and convolution subproducts have
polynomial logarithmic sizes as well, as follows from
\eqref{eq:resolvent-recurrence} and the degree bounds.
Rational integration of a monomial uses a power of the
segment vector and division by its order plus one. These
quantities have polynomial bit lengths for the indicated
truncation order. Thus rounded operations to polynomial
guard precision suffice for each quadrature. Across the
transport stages there are polynomially many stage
conditioning constants just bounded. Their product has
polynomial logarithm. Choosing the guard precision from this
product keeps every computed jet within the contour margin
and the final error budget, without feeding the quadrature
precision back into the stage conditioning estimates.

\subsection{Scalar, frame and block evaluation}

For a selected original root \(\mu(c)\), its higher
coefficients follow from \(f(t,\mu(t))=0\). At each order the
unknown coefficient appears linearly with divisor
\(f_x(c,\mu(c))\), the product of the center root differences.
The separation bound shows that its inverse has polynomial
logarithmic magnitude. The analytic norm bound on the disk
controls the sizes of the root coefficients, and evaluation
of the defining polynomial at each order uses truncated
convolutions. These expansions use at most the degree of
\(f\) as the number of factors in a power. Thus their
intermediate sizes and the per-order Lipschitz bounds, in a
fixed small neighborhood of the exact coefficients, have
polynomial logarithms. This gives a polynomial guard budget
after multiplying the per-order bounds. Formal division
by \(a\), whose center value is a nonzero rational of
polynomial bit length, gives the coefficients of
\(\lambda(t)=\mu(t)/a(t)\), with the same cost bound.

In the variable \(v\), \(\ell/R\le1/1024\) and
\(\lambda(c+\ell v)\) is bounded by \(\Lambda\) on
\(\abs{v}\le3\). To form the scalar exponent, integrate the
truncated series from \(-1\) to 1 and multiply by
\(\Omega\ell\). Cauchy's estimate bounds the omitted part by
\(\Omega\ell\,\Lambda\,3^{-L}\) up to a fixed constant.
Only \(O(\log^+\Omega)\) additional precision bits are needed
beyond those for the norm bound and specified output precision.
Project the computed real part of the exponent to the
nonpositive half-line if necessary. This cannot increase the
exponent error. The exponential has Lipschitz constant one on
the closed left half-plane, by integrating its derivative
along the segment between two input points. A binary complex
exponential there can be evaluated by halving the argument
until its modulus is at most one, using its Taylor series,
and squaring back. At every scale the exact value has
magnitude at most one. If the current absolute error is
\(e\le1\), the error in the next squaring is at most \(3e\)
plus rounding. The number of halvings is logarithmic in the
argument magnitude, and the resulting guard precision is
linear in that number plus the target precision. This
algorithm implements the forward scalar accuracy required
for \eqref{eq:forward}.

Compute the series of \(W,W^{-1}\) in the panel variable
from their respective linear ODEs. For a left-sided
equation \(Y'=D Y\) the recursion is
\((k+1)Y_{k+1}=\sum_{h=0}^k D_h Y_{k-h}\). The right-sided
equations use the reverse product order. The series of
\(D_a\) is obtained by convolution, and the same linear
recursions give \(V_a\) and its inverse. Their analytic
norm bounds on \(\abs{v}\le3\) have polynomial logarithms.
Cauchy's estimate therefore gives polynomial truncation
order on \([-1,1]\) for any polynomial number of accuracy
bits. On this many coefficients, each recursion step has
polynomial logarithmic sizes and Lipschitz bounds, by the
analytic coefficient bounds and the number of products.
The change from \(\tau\) to \(v\) multiplies the \(k\)th
coefficient by \((\ell/R)^k\). The final normalization,
convolutions and sums thus require only polynomial guard
precision. This proves the required work, storage, and
absolute operator error for \eqref{eq:forward}.
\section{Reproducing the crossing certificate}\label{app:certificate}

In the coordinate \(u=(t-\tfrac12)/\eta\) write the state
as \((I+r\cdot\sigma)/2\). The Pauli commutators give
\begin{equation}\label{eq:bloch}
 \begin{aligned}
 \frac{dr}{du}&=G(u)r,\\
 G(u)r&=2a(u)\times r
       -4\gamma\bigl(h(u)^2 I-a(u)a(u)^\top\bigr)r,
 \qquad a(u)=(g,0,u),\quad h(u)=\norm{a(u)}_2.
 \end{aligned}
\end{equation}
This evolution contracts Euclidean norm. Put
\(L=2^{79}\), \(U=16\), \(v=a/h\), and \(e_z=(0,0,1)\).
The initial vector at \(-L\) is \(e_z\), and the
final probability is \((1+e_z^\top r(L))/2\).

\subsection{Two finite tails}

Both \(G\) and \(G^\top\) annihilate \(v\).
On \(v^\perp\) the eigenvalues are
\(-4\gamma h^2\pm 2\ii h\), and in a rotating orthonormal
frame the restriction is the scalar damping plus a fixed
planar skew matrix times \(2h\). Its inverse in that
frame has norm at most \(1/(2h)\). The derivative of the
inverse in the rotated frame has norm at most
\(\abs{h'}/h^2\), since each eigenvalue \(\lambda\) obeys
\(\abs{\lambda'}\le 2\abs{h'}\abs{\lambda}/h\).
The frame rotation angle has speed \(g/h^2\) and second
derivative bounded by \(2g/h^3\).

On the left tail, let \(w=-v\) and solve
\(G\chi=w'\) on the transverse plane. On the right tail,
let \(w=v\) and solve \(G^\top\chi=w'\) there. In
either case
\[
 \norm{\chi}_2\le\frac{g}{2h^3},\qquad
 \norm{\chi'}_2
 \le \frac{2g}{h^4}+\frac{g^2}{2h^5}
 \le\frac{5g}{2\abs{u}^4}.
\]
The derivative bound accounts for the inverse derivative
in the rotating frame, the derivative of the angular speed,
and the derivative of the frame on the resulting vector,
respectively. The last inequality uses \(h\ge g\) and
\(h\ge\abs{u}\).

On the left, \(r-w-\chi\) satisfies the contractive
equation with source \(-\chi'\), since \(Gw=0\).
The initial mismatch \(\norm{e_z+v(-L)}_2\) is at most
\(g/L\). The endpoint \(\chi\) bounds and the integral of
\(\norm{\chi'}_2\) show that replacing \(r(-U)\) with
\(-v(-U)\) changes it by at most \(g/L+2g/U^3\).
On the right, \(w^\top G=0\), and thus
\[
 (w^\top r)'=(\chi^\top r)'-\chi'{}^\top r .
\]
With \(\norm{r}_2\le1\), the change in \(w^\top r\)
on this tail is at most \(2g/U^3\). Replacing \(w(L)\)
by \(e_z\) costs at most \(g/L\). The probability error
from the two tails is at most
\begin{equation}\label{eq:tail-error}
 \frac{g}{L}+\frac{2g}{U^3}<0.000244140626.
\end{equation}
The inverse on the transverse plane is the same
integration-by-parts mechanism as in
\cite[Equation (17)]{afgg}. Here it is applied only on
the tails of a finite interval. After rescaling, the
crossing dynamics on \([-U,U]\) have no small adiabatic
parameter as \(\eta\) decreases.

\subsection{Exactly bounded polynomial residuals}

Use steps \(h_0=1/512\) on \([-U,U]\), giving 16384
panels, each with variable \(x\in[0,1]\) and generator
\(A_0+A_1x+A_2x^2=h_0G(u_{\rm left}+h_0x)\) from
\eqref{eq:bloch}. Starting from \(-v(-U)\) rounded
componentwise to \(2^{-64}\), let \(p_0\) be the initial
dyadic vector of a panel. Compute \(p_1,\ldots,p_{16}\)
by
\[
 p_{k+1}=\operatorname{round}_{64}
          \left(\frac{1}{k+1}
              \sum_{j=0}^{2}A_j p_{k-j}\right),
 \qquad 0\le k<16,
\]
where indices below zero denote zero, and rounding is
to a nearest multiple of \(2^{-64}\), with midpoint
ties rounded upward. Use \(\sum_{k=0}^{16}p_k\)
as the next panel's initial vector, without extra rounding.
If \(P(x)=\sum_{k=0}^{16}p_k x^k\), the coefficient
of \(x^k\) in the residual is
\[
 (k+1)p_{k+1}-\sum_{j=0}^2 A_j p_{k-j},
 \qquad 0\le k\le18,
\]
with coefficients outside the range of \(P\) taken
as zero. The sum of the absolute entries of these exact
rational coefficients bounds the integral of the residual
norm on that panel. Contractive Duhamel and the exact
joins allow the sums to be added over panels. The result is
less than \(2.33\cdot10^{-14}\) for \(\gamma=0\) and
\(9.59\cdot10^{-15}\) for \(\gamma=1/4\).

The axes are \((\pm 1,0,32)/\sqrt{1025}\), with signs
appropriate to \(-v(-U)\) and \(v(U)\). The rounding
used for the axes applies integer square roots to the
scaled squared components and restores their signs.
It decreases component magnitudes, keeping both norms at most one.
The sum of the two axis errors in Euclidean norm is at
most \(4\cdot2^{-64}\). Pair the computed \(P(1)\) on
the last panel with the rounded \(v(U)\) and add one
before dividing by two. The exact rational core values
round to \(0.455939349026374\) and
\(0.491875304432194\). Adding and subtracting the bound
in \eqref{eq:tail-error}, half the vector residual
bound, and \(2\cdot2^{-64}\) gives the outward-rounded
intervals in \cref{tab:crossing}. The bundled script
records the rational core values and error bounds, so
the interval comparisons require no floating-point
rounding assumptions.
\clearpage

\end{document}